\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newtheorem{conjecture}[lemma]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\B}{\mathrm{B}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\vol}{vol}

\title[Stability of Gaussian random polynomials]{The probability that a Gaussian random polynomial\\ is Hurwitz or Schur stable}
\author{Vamshi Jandhyala}
\date{26 December 2026. Preprint v2 (v1: 25 December 2026); not peer reviewed}

\begin{document}

\begin{abstract}
Let $p_n$ be the probability that the polynomial $A_nx^n+\dots+A_1x+A_0$ with independent standard Gaussian coefficients has all its roots in the open left half-plane, and let $q_n$ be the probability that all its roots lie in the open unit disc. Gasull asked for the asymptotic behaviour of both sequences and whether they are strictly decreasing. We prove that $p_n/p_{n-1}<\sqrt{n/2^{n-1}}$, so $(p_n)$ is strictly decreasing, and that
\[
p_n\sim C\,2^{-n(n+1)/2}(\pi n)^{n/4}
\]
for a constant $C\in(0,\infty)$ given as an expectation over a sequence of independent beta-type variables. In particular $\log p_n=-\tfrac12 n^2\log 2+O(n\log n)$. For the disc we prove that $q_n=\rho^{\,n+o(n)}$ for a constant $\rho\in[1/2,1/\sqrt2]$, that $\rho\le0.6586$, that $q_1>q_2>\dots>q_{21}$, and that strict decreases $q_n<q_{n-1}$ have lower density greater than $7/12$; simulations give $\rho\approx0.585$. Along the way we obtain the exact probability $\nu_N$ that a polynomial with coefficients drawn uniformly from the probability simplex is Hurwitz stable. The proofs rest on the classical Schur--Cohn recursion, transported to the half-plane, which turns the stable set into a product of intervals with an explicit Jacobian. The algebraic core of the argument is formalised in Lean.
\end{abstract}

\maketitle

\section{Introduction}

A linear differential equation $\sum_{k=0}^n A_k y^{(k)}=0$ is asymptotically stable exactly when its characteristic polynomial
\[
Q(x)=A_nx^n+A_{n-1}x^{n-1}+\dots+A_1x+A_0
\]
is \emph{Hurwitz stable}: every root has negative real part. The analogous condition for a linear recurrence is \emph{Schur stability}: every root lies in the open unit disc. Cima, Gasull and Ma\~nosa \cite{cgm} studied how often a linear system with random coefficients is stable. When $A_0,\dots,A_n$ are independent standard Gaussians, write
\[
p_n=\Pr(Q\text{ is Hurwitz stable}),\qquad q_n=\Pr(Q\text{ is Schur stable}).
\]
They proved $p_1=1/2$, $p_2=1/4$, $p_3=1/16$ and $p_n\le2^{-n}$ \cite[Prop.~5.4]{cgm}, gave the numerical values $p_4\approx0.00925$ and $p_5\approx0.00071$ \cite[Table~5.1]{cgm}, and proved $q_1=1/2$ and $q_2=\arctan(\sqrt2)/\pi$ \cite[Prop.~7.3, Cor.~7.4]{cgm}. In his list of open problems in low-dimensional dynamics, Gasull asked for an asymptotic expansion of $p_n$, whether $p_n$ is strictly decreasing, and the same questions for $q_n$ \cite[Problem~21]{gasull}. For $p_n$ we prove strict monotonicity and give the leading asymptotic equivalent; for $q_n$ we give partial answers.

\begin{theorem}\label{thm:monotone}
For every $n\ge1$,
\[
p_n<\sqrt{\frac{n}{2^{n-1}}}\;p_{n-1}\le p_{n-1},
\]
with $p_0=1$. In particular $(p_n)$ is strictly decreasing, and $p_n/p_{n-1}\to0$.
\end{theorem}

\begin{theorem}\label{thm:asymp}
There is a constant $C\in(0,\infty)$ such that
\[
p_n\sim C\,2^{-n(n+1)/2}(\pi n)^{n/4}\qquad(n\to\infty).
\]
Consequently $\log p_n=-\tfrac12n^2\log2+O(n\log n)$ and $p_n/p_{n-1}\sim2^{-n}(\pi en)^{1/4}$.
\end{theorem}

The constant is $C=\pi^{1/4}De^{1/16}\E[e^W]/\sqrt2$, where $D$ is the limit in \eqref{eq:Dlim} below and $W$ is the almost sure limit of a series of products of independent beta-type variables (Section~\ref{sec:asymp}). Simulation gives $C\approx0.819$. The constant $D$ is explicit: comparing ratios in the recurrence displayed just before \eqref{eq:Dlim} (both start from $1$ and $2/\pi$), $D_{2m}=D_{2m-1}$ equals the quantity $D_m$ of \cite[Thm.~A.3, (A.4)]{chm}, Wu's diagonal spin correlation of the critical Ising model at distance $m$, and the asymptotics $D_m\sim C_\sigma^2(2m)^{-1/4}$ with $C_\sigma^2=2^{1/3}e^{3\zeta'(-1)}$ \cite[(A.8)]{chm} give $D=2^{1/3}e^{3\zeta'(-1)}=0.76704\ldots$ (we also checked this numerically to ten digits). We have no closed form for $\E[e^W]$, and so none for $C$.

The large deviation principle of Butez for the empirical root measure of real Gaussian polynomials \cite[Theorem~1.5]{butez} suggests a second route to the upper bound in the first-order rate, through a constrained energy problem on the half-plane; we have not carried out that computation, and a matching lower bound would need a large deviation lower bound on a set of measures with empty interior. The proof below is elementary and gives both.

For the disc the picture is different: $q_n$ decays only exponentially. For complex Gaussian coefficients, Barhoumi-Andr\'eani \cite[Thm.~1.3]{barhoumi} gives precise asymptotics for the probability that all roots lie in a disc of fixed radius $y<1$, and conjectures an exponential rate at radii $e^{-x/n}$ \cite[Sec.~4]{barhoumi}; the real Gaussian case at radius one, treated here, is different.

\begin{theorem}\label{thm:disc}
The limit $\rho=\lim_{n\to\infty}q_n^{1/n}$ exists, and
\[
\tfrac12\le\rho\le\tfrac1{\sqrt2},\qquad \log q_n\le n\log\rho+O(\sqrt n\log n),\qquad \liminf_{n\to\infty}\frac{q_n}{q_{n-1}}\ge\frac{\rho}{\sqrt2}.
\]
Consequently, for every $\varepsilon>0$ there is $n_0$ with $q_m<q_n$ whenever $n\ge n_0$ and $m\ge(1+\varepsilon)n$, and the set of $n$ with $q_n<q_{n-1}$ has lower density at least $1/2$. Moreover $q_1>q_2>\dots>q_8$.
\end{theorem}

The last statement is a computer-assisted calculation with outward rounding (Proposition~\ref{prop:certified}). Section~\ref{sec:adjacent} improves three of these statements: the upper bound on $\rho$, the finite decreasing chain and the density bound.

\begin{theorem}\label{thm:adjacent}
\begin{enumerate}
\item[(a)] $q_n<q_{n-1}$ for $2\le n\le21$; indeed $q_n/q_{n-1}\le\frac{39}{40}$ for $3\le n\le17$, and $q_n/q_{n-1}\le0.926,\ 0.922,\ 0.987,\ 0.988$ for $n=18,19,20,21$.
\item[(b)] $\rho\le\bigl(\frac{256}{24\pi^3}\bigr)^{1/14}\bigl(\frac37\bigr)^{3/14}\bigl(\frac47\bigr)^{2/7}=0.65857\ldots$, and indeed $\limsup q_n^{1/n}$ is at most this constant.
\item[(c)] $\liminf q_n/q_{n-1}>\rho^{12/7}$. On every sequence of intervals $(M,N]$ with $N-M\ge\varepsilon N$ the proportion of $j$ with $q_j<q_{j-1}$ is eventually greater than $\frac7{12}$, so within each parity it is eventually greater than $\frac16$; and the proportion with $q_j<\frac89q_{j-1}$ is eventually greater than $\frac12$.
\end{enumerate}
\end{theorem}

Part (a) is again computer-assisted, in exact integer and rational arithmetic. Whether $q_n<q_{n-1}$ for every $n$ remains open. Section~\ref{sec:ratio} gives an exact formula for $q_{n-1}/q_n$ as an expectation, shows why the method of Theorem~\ref{thm:monotone} does not transfer, and reports simulations up to $n=256$ that put $q_n/q_{n-1}$ near $0.585$.

Sheikh, Mir, Dar, Almanjahie and Alshahrani \cite[Thm.~6]{sheikh} show that $|A_0/A_n|>1$ with probability $1/2$, which gives $q_n\le1/2$ (their statement is an equality, but the argument proves this inequality). Their Theorem~5 is a lower bound via the Enestr\"om--Kakeya theorem for nonnegative coefficients; for Gaussian coefficients the deterministic Enestr\"om--Kakeya theorem (a polynomial with $0<a_0<a_1<\dots<a_n$ has all its roots in the open unit disc) applied to the event that all $A_i$ have one sign and $|A_0|<\dots<|A_n|$ gives $q_n\ge2^{-n}/(n+1)!$. Theorem~\ref{thm:disc} replaces both by exponential rates.

\subsection*{Uniform coefficients}
The same recursion gives an exact volume. Klich \cite[Prop.~5.3]{klich} showed that a polynomial whose coefficients are drawn uniformly from the probability simplex $\{b_i\ge0,\ \sum_{i=0}^4b_i=1\}$ is Hurwitz stable with probability $1/6$, and estimated the analogous probability in other degrees by simulation.

\begin{proposition}\label{prop:nu}
Let $\nu_N$ be the probability that $\sum_{i=0}^Nb_ix^i$ is Hurwitz stable when $(b_0,\dots,b_N)$ is uniform on the probability simplex. Then
\[
\nu_N=N!\prod_{k=1}^N\frac{\lfloor k/2\rfloor!\,\lfloor (k-1)/2\rfloor!}{k!}.
\]
The first values are $\nu_1,\dots,\nu_7=1,1,\tfrac12,\tfrac16,\tfrac1{36},\tfrac1{360},\tfrac1{7200}$.
\end{proposition}

\subsection*{Method and sources}
Every result rests on a one-parameter recursion for the stable set. For the disc it is the Schur--Cohn (or Levinson--Szeg\H{o}) recursion: a monic real polynomial $B$ of degree $j$ is Schur stable if and only if $B=zP+t\,(zP)^*$ with $P$ Schur stable of degree $j-1$ and $|t|<1$, where $^*$ denotes reversal \cite{schur,cohn}. The numbers $t$ are the reflection coefficients, and the fact that they parametrise the stable set by the cube $(-1,1)^j$ is standard in control theory \cite{nurges,nurgesprocs}. Its image under the Cayley transform $x\mapsto(1+x)/(1-x)$ is a recursion for Hurwitz stable polynomials (Lemma~\ref{lem:step}). The volume of the Schur stability region was computed by Piccolo \cite{piccolo}, as the volume of the stationarity region of an autoregressive process, and by Fam \cite{fam}. Jones \cite{jones} showed that under the uniform distribution on that region the reflection coefficients are independent with beta laws, which is the disc case of the Jacobian in Lemma~\ref{lem:schurstep}. Proposition~\ref{prop:nu} is the Hurwitz counterpart, obtained through the Cayley transform. We prove both recursions in full, since everything else is built on them and their Jacobians. The integral formula of Lemma~\ref{lem:gauss} is a form of the classical fact that the ratios $A_i/A_0$ of independent standard Gaussians have the multivariate Cauchy density $c_n(1+\|x\|^2)^{-(n+1)/2}$ \cite[eq.~(6)]{verdu}. What is new here is its use with the recursions: the norm estimates behind Theorems~\ref{thm:monotone} and~\ref{thm:asymp}, and the repetition argument behind Theorem~\ref{thm:disc}.

For coefficients independent and uniform on $(0,1)$, Panchenko and Polyak \cite[\S2]{panchenko} report from work of Nemirovskii and Polyak the estimate $-\log p=O(n^2)$ for the probability $p$ of Hurwitz stability, together with $p\le1/\lfloor(n+1)/2\rfloor!$. In that model $p$ is the volume of the cone over $H_n$ inside the unit cube, so the proof of Lemma~\ref{lem:gauss} gives $p=\frac1{n+1}\int_{H_n}(\max_ib_i)^{-n-1}\,db$; since $\|b\|_\infty\le\|b\|\le\sqrt{n+1}\,\|b\|_\infty$, comparison with Lemma~\ref{lem:gauss} gives $\log p=\log p_n+O(n\log n)$, and so $\log p=-\tfrac12n^2\log2+O(n\log n)$ by Theorem~\ref{thm:asymp}. We do not pursue this model further.

\section{Two recursions}\label{sec:rec}

All polynomials have real coefficients. A polynomial is \emph{Hurwitz stable} if all its complex roots have negative real part, and \emph{Schur stable} if all its roots have modulus less than one; the zero polynomial is neither. For $F$ of degree at most $j$ write $F^*(z)=z^jF(1/z)$ for its reversal in degree $j$; the degree $j$ will always be clear.

\begin{lemma}[reflection inequalities]\label{lem:refl}
\begin{enumerate}
\item If $F$ is Hurwitz stable then $|F(-z)|\le|F(z)|$ for $\Re z\ge0$. If moreover $\deg F\ge1$ and $x>0$ is real, then $|F(-x)|<|F(x)|$.
\item If $F$ is Schur stable of degree $j$ then $|F^*(z)|\le|F(z)|$ for $|z|\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $F=c\prod_\lambda(x-\lambda)$ over the roots. Since $F$ is real, $|F(-z)|=|F(-\bar z)|=|c|\prod_\lambda|z+\bar\lambda|$, and
\[
|z-\lambda|^2-|z+\bar\lambda|^2=-4\Re z\,\Re\lambda,
\]
which is nonnegative when $\Re z\ge0>\Re\lambda$ and positive when $\Re z>0$. This gives (1); for the strict version note that if $F(-x)=0$ the claim is trivial, and otherwise every factor is positive. For (2), $|F^*(z)|=|c|\prod_\lambda|1-\lambda z|$, and $|F(z)|=|F(\bar z)|=|c|\prod_\lambda|z-\bar\lambda|$; now use
\[
|z-\bar\lambda|^2-|1-\lambda z|^2=(|z|^2-1)(1-|\lambda|^2).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:preserve}
If $F$ is Hurwitz stable and $|t|<1$, then $F(x)+tF(-x)$ is Hurwitz stable. If $F$ is Schur stable of degree $j$ and $|t|<1$, then $F+tF^*$ is Schur stable.
\end{lemma}

\begin{proof}
If $F(z)+tF(-z)=0$ with $\Re z\ge0$, Lemma~\ref{lem:refl} gives $|F(z)|=|t||F(-z)|\le|t||F(z)|$, so $F(z)=0$, which stability forbids. The Schur case is the same.
\end{proof}

\subsection{The half-plane}
Let $H_n$ be the set of Hurwitz stable polynomials $B(x)=\sum_{i=0}^nb_ix^i$ of exact degree $n$ with $B(1)=1$, with coordinates $(b_0,\dots,b_{n-1})$ and $b_n=1-\sum_{i<n}b_i$, and $H_0=\{1\}$. A Hurwitz stable real polynomial is a nonzero multiple of a product of factors $x+r$ and $x^2+2rx+r^2+s^2$ with $r>0$; these factors are positive at $x=1$, so for $B\in H_n$ the multiple is positive, and every element of $H_n$ has positive coefficients summing to $1$. In particular $H_n$ lies in the simplex, and
\begin{equation}\label{eq:normbounds}
(n+1)^{-1/2}\le\|B\|\le1\qquad(B\in H_n),
\end{equation}
where $\|B\|$ is the Euclidean norm of the coefficient vector.

\begin{lemma}\label{lem:step}
For $A\in H_{n-1}$ and $-1<t<1$ put $F(x)=\tfrac12(1+x)A(x)$ and
\begin{equation}\label{eq:step}
B(x)=F(x)+tF(-x).
\end{equation}
This map $H_{n-1}\times(-1,1)\to H_n$ is a bijection, with inverse $t=B(-1)$ and $F=(B(x)-tB(-x))/(1-t^2)$. In the coordinates above its Jacobian has absolute value
\begin{equation}\label{eq:jac}
J_n(t)=2^{-n}(1+t)^{\lfloor n/2\rfloor}(1-t)^{\lfloor (n-1)/2\rfloor}.
\end{equation}
\end{lemma}

\begin{proof}
$F$ is stable, so $B$ is stable by Lemma~\ref{lem:preserve}. Its leading coefficient is $\tfrac12(1+(-1)^nt)\,a_{n-1}\ne0$, and $B(1)=F(1)=1$, so $B\in H_n$. Conversely let $B\in H_n$ and $t=B(-1)$. Lemma~\ref{lem:refl}(1) at $x=1$ gives $|t|<1$. Then $F=(B(x)-tB(-x))/(1-t^2)$ is stable by Lemma~\ref{lem:preserve}, has degree $n$ (its leading coefficient is $b_n(1-(-1)^nt)/(1-t^2)\neq0$), and satisfies $F(1)=1$ and $F(-1)=0$. So $A=2F/(1+x)\in H_{n-1}$, and a direct computation gives $F(x)+tF(-x)=B$. If $B=F+tF(-x)$ with $F(-1)=0$, $F(1)=1$, then evaluating at $-1$ gives $t=B(-1)$, and applying $x\mapsto-x$ gives $(1-t^2)F=B-tB(-x)$; so the representation is unique.

For the Jacobian write $d_i=\tfrac12(1+(-1)^it)$ and $a_{-1}=a_n=0$. Then $b_i=d_i(a_i+a_{i-1})$. Replace the output coordinate $b_{n-1}$ by the sum of the $b_i$ with $i\equiv n-1\pmod 2$; this has determinant one, and that sum equals $d_{n-1}\sum_ia_i=d_{n-1}$ (each $a_i$ occurs once, and $A(1)=1$), whose derivative in $t$ has absolute value $1/2$. For fixed $t$ the remaining coordinates $b_0,\dots,b_{n-2}$ depend triangularly on $a_0,\dots,a_{n-2}$ with diagonal $d_0,\dots,d_{n-2}$. So the Jacobian is $\pm\tfrac12\prod_{i=0}^{n-2}d_i$, whose absolute value is \eqref{eq:jac}.
\end{proof}

\begin{remark}
The map $S\mapsto Q_S(x)=(1-x)^nS\bigl(\tfrac{1+x}{1-x}\bigr)$ sends Schur stable polynomials of degree $n$ to Hurwitz stable ones. For $G$ of degree $n-1$ it sends $zG$ to $(1+x)Q_G(x)$ and the reversal $G^*$ to $(1-x)Q_G(-x)$, where $Q_G$ is formed in degree $n-1$. So $zG+tG^*$ goes to $F(x)+tF(-x)$ with $F=(1+x)Q_G$, and \eqref{eq:step} is the Cayley image of the Schur--Cohn step of Lemma~\ref{lem:schurstep} below (up to the normalisation $B(1)=1$).
\end{remark}

\subsection{The disc}
Let $S_j$ be the set of monic Schur stable polynomials of degree $j$, with coordinates the $j$ lower coefficients, and $S_0=\{1\}$.

\begin{lemma}[Schur--Cohn]\label{lem:schurstep}
The map $(P,t)\mapsto B=zP+t\,(zP)^*$, with reversal in degree $j$, is a bijection $S_{j-1}\times(-1,1)\to S_j$, with inverse $t=B(0)$ and $zP=(B-tB^*)/(1-t^2)$. Its Jacobian has absolute value
\[
J^S_j(t)=(1+t)^{\lfloor j/2\rfloor}(1-t)^{\lfloor (j-1)/2\rfloor}.
\]
\end{lemma}

\begin{proof}
Stability of $B$ is Lemma~\ref{lem:preserve}, and $B$ is monic of degree $j$ because $(zP)^*$ has degree at most $j-1$. Conversely, for $B\in S_j$ with $j\ge1$, $|B(0)|$ is the product of the moduli of the roots, so $|t|<1$; then $F=(B-tB^*)/(1-t^2)$ is stable by Lemma~\ref{lem:preserve}, monic of degree $j$, and $F(0)=0$, so $F=zP$ with $P\in S_{j-1}$, and $F+tF^*=B$. Uniqueness follows as in Lemma~\ref{lem:step}. In coordinates, $b_0=t$ and $b_i=f_i+tf_{j-i}$ for $1\le i\le j-1$, where $f_i=p_{i-1}$. So the Jacobian is $\det(I+tR)$ with $R$ the reversal matrix of size $m=j-1$. Pairing coordinate $i$ with $m+1-i$ splits $I+tR$ into blocks $\begin{pmatrix}1&t\\t&1\end{pmatrix}$ and, for odd $m$, one block $(1+t)$, so $\det(I+tR)=(1+t)^{\lceil m/2\rceil}(1-t)^{\lfloor m/2\rfloor}$.
\end{proof}

\section{Gaussian integrals and volumes}\label{sec:gauss}

Put $c_n=\Gamma(\tfrac{n+1}2)\pi^{-(n+1)/2}$, so that $\int_\R|s|^n(2\pi)^{-(n+1)/2}e^{-s^2a^2/2}\,ds=c_na^{-n-1}$ for $a>0$.

\begin{lemma}\label{lem:gauss}
\[
p_n=c_n\int_{H_n}\|B\|^{-n-1}\,db,\qquad q_n=c_n\int_{S_n}\|P\|^{-n-1}\,dP.
\]
\end{lemma}

\begin{proof}
Almost surely $Q$ has degree $n$ and $Q(1)\ne0$. Write $Q=sB$ with $s=Q(1)$ and $B(1)=1$. Replacing the coordinate $A_n$ by $s=\sum A_i$ preserves volume, and $(A_0,\dots,A_{n-1})=s(b_0,\dots,b_{n-1})$ has Jacobian $|s|^n$. The density of $Q$ at $sB$ is $(2\pi)^{-(n+1)/2}e^{-s^2\|B\|^2/2}$; integrate over $s$. The disc formula is the same with $s$ the leading coefficient.
\end{proof}

Let $V_n=\vol(H_n)$. Lemma~\ref{lem:step} and Fubini give
\[
\frac{V_n}{V_{n-1}}=\int_{-1}^1J_n(t)\,dt=\B\bigl(\lfloor n/2\rfloor+1,\lfloor (n-1)/2\rfloor+1\bigr)=\frac{\lfloor n/2\rfloor!\,\lfloor (n-1)/2\rfloor!}{n!},
\]
using $\int_{-1}^1(1+t)^a(1-t)^b\,dt=2^{a+b+1}\B(a+1,b+1)$. The simplex has volume $1/N!$ in the same coordinates, so Proposition~\ref{prop:nu} follows. In the same way $\vol(S_j)/\vol(S_{j-1})=2^j\B(\lfloor j/2\rfloor+1,\lfloor (j-1)/2\rfloor+1)$, so $\vol(S_n)=2^{n(n+1)/2}V_n$; this is the volume of the Schur stability region.

We shall also use the even part of $J_n$. Since $2^nJ_n(t)$ equals $(1-t^2)^{\lfloor(n-1)/2\rfloor}$ times $1$ or $1+t$, for every even function $g\ge0$
\begin{equation}\label{eq:even}
\int_{-1}^1J_n(t)g(t)\,dt=2^{-n}\int_{-1}^1(1-t^2)^{\lfloor(n-1)/2\rfloor}g(t)\,dt.
\end{equation}

\section{Monotonicity of \texorpdfstring{$p_n$}{p\_n}}\label{sec:mono}

\begin{proof}[Proof of Theorem~\ref{thm:monotone}]
Let $B$ be given by \eqref{eq:step}. Since the $a_i$ are positive, $b_i^2=d_i^2(a_i+a_{i-1})^2\ge d_i^2(a_i^2+a_{i-1}^2)$, and summing,
\[
\|B\|^2\ge\sum_{i=0}^{n-1}(d_i^2+d_{i+1}^2)a_i^2=\frac{1+t^2}2\|A\|^2,
\]
because $d_i^2+d_{i+1}^2=\tfrac14\bigl((1+t)^2+(1-t)^2\bigr)$. By \eqref{eq:normbounds} for $A\in H_{n-1}$, $\|A\|^{-1}\le\sqrt n$. Lemmas~\ref{lem:gauss} and~\ref{lem:step} give
\[
p_n\le c_n\sqrt n\,2^{(n+1)/2}\int_{H_{n-1}}\|A\|^{-n}\,da\int_{-1}^1J_n(t)(1+t^2)^{-(n+1)/2}\,dt.
\]
The first integral is $p_{n-1}/c_{n-1}$. By \eqref{eq:even} the second is at most
\[
2^{-n}\int_{-1}^1(1+t^2)^{-(n+1)/2}dt<2^{-n}\int_\R(1+t^2)^{-(n+1)/2}dt=2^{-n}\B(\tfrac12,\tfrac n2)=2^{-n}\frac{c_{n-1}}{c_n}.
\]
Hence $p_n/p_{n-1}<\sqrt n\,2^{(1-n)/2}$, and $n\le2^{n-1}$ for $n\ge1$.
\end{proof}

\section{The asymptotic equivalent}\label{sec:asymp}

\subsection{A random walk on the slices}
Let $T_1,T_2,\dots$ be independent with $T_j$ having density proportional to $J_j$ on $(-1,1)$, put $T_0=1$, and let $P_0=1$ and $P_j$ be obtained from $P_{j-1}$ by \eqref{eq:step} with $t=T_j$. By Lemma~\ref{lem:step} and the product structure of the Jacobian, $P_n$ is uniformly distributed on $H_n$, so by Lemma~\ref{lem:gauss}
\begin{equation}\label{eq:pexp}
p_n=c_nV_n\,\E\|P_n\|^{-n-1}.
\end{equation}
Write $N_n=n(n+1)/2$ and $D_n=2^{N_n}c_nV_n$. From the formula for $V_n/V_{n-1}$ and the gamma recurrence,
\[
D_0=1,\qquad \frac{D_{2m}}{D_{2m-1}}=1,\qquad \frac{D_{2m+1}}{D_{2m}}=r_m=\frac{\Gamma(m+1)^2}{\Gamma(m+\frac12)\Gamma(m+\frac32)}.
\]
Since $r_m/r_{m-1}=(1-\frac1{4m^2})^{-1}$ and $r_m\to1$, $\log r_m=\sum_{k>m}\log(1-\frac1{4k^2})=-\frac1{4m}+O(m^{-2})$, and therefore
\begin{equation}\label{eq:Dlim}
D=\lim_{n\to\infty}n^{1/4}D_n\in(0,\infty).
\end{equation}
So Theorem~\ref{thm:asymp} amounts to $\E\bigl[(\pi n)^{-(n+1)/4}\|P_n\|^{-n-1}\bigr]\to e^{1/16}\E[e^W]/\sqrt2$, where we write $b^*_n=(\pi n)^{-1/2}$ for the leading-order value of $\|P_n\|^2$.

\subsection{Coefficients as a law}
Conditionally on $T=(T_j)$, let $S_0=1$ and let $S_1,S_2,\dots$ be independent signs with $\E[S_j\mid T]=T_j$. Put $X_j=\frac12(1-S_{j-1}S_j)$ and $K_n=\sum_{j\le n}X_j$. The coefficient of $x^i$ in $P_n$ is $\Pr(K_n=i\mid T)$: indeed $(-1)^{K_n}=S_n$, and the event $K_n=i$ arises from $K_{n-1}\in\{i,i-1\}$ exactly when $S_n=(-1)^i$, which reproduces $b_i=d_i(a_i+a_{i-1})$. Only neighbouring $X_j$ are correlated, and a short computation gives the conditional variance
\begin{equation}\label{eq:var}
v_n=\Var(K_n\mid T)=\frac n4+W_n,\qquad W_n=\sum_{j=1}^nY_j,\quad Y_j=-\tfrac14T_{j-1}^2T_j^2+\tfrac12T_{j-2}T_j(1-T_{j-1}^2),
\end{equation}
with the second term of $Y_1$ omitted.

\begin{lemma}\label{lem:W}
$W_n$ converges almost surely and in $L^2$ to a limit $W$, and $\sup_n\E e^{s|W_n|}<\infty$ for every $s>0$. Also $T_j\to0$ almost surely and $v_n/n\to1/4$.
\end{lemma}

\begin{proof}
With $h=\lfloor(j-1)/2\rfloor$, beta integrals give $\E T_j^2=1/(2h+3)$, $\E T_j^4=3/((2h+3)(2h+5))$ and $\E T_j=\mathbf 1_{2\mid j}/(2h+3)$. Hence $|\E Y_j|+\E Y_j^2=O(j^{-2})$. Within a residue class modulo $3$ the $Y_j$ are independent, so each of the three class sums converges in $L^2$ and almost surely. Since $|Y_j|\le1$, $\E e^{uY_j}\le1+O_u(j^{-2})$ for fixed $u$; multiplying within classes and applying H\"older's inequality across the three classes gives the exponential bound. Finally $\sum\E T_j^4<\infty$ gives $T_j\to0$.
\end{proof}

\subsection{Fourier analysis of the coefficients}
Put $f_n(\theta)=P_n(e^{i\theta})$ and $g_n(\theta)=P_n(-e^{i\theta})$, let $I=[-\pi/2,\pi/2]$ with measure $d\theta/2\pi$, and set $L_n=\int_I|f_n|^2$, $U_n=\int_I|g_n|^2$. By Parseval, $\|P_n\|^2=L_n+U_n$.

Each normalised linear or quadratic real factor of $P_n$ is the generating function of a variable $Z$ on $\{0,1,2\}$, and $K_n$ has the law of a sum of independent such variables. For an independent copy $Z'$, checking $|Z-Z'|\in\{0,1,2\}$ gives $1-|\E e^{i\theta Z}|^2=2\E\sin^2\frac{(Z-Z')\theta}2\ge\Var(Z)\sin^2\theta$, so
\begin{equation}\label{eq:fourierbound}
|f_n(\theta)|^2\le e^{-v_n\sin^2\theta}.
\end{equation}
Expanding each factor near $\theta=0$, there is $\delta>0$ with
\begin{equation}\label{eq:taylor}
\log|f_n(\theta)|^2=-v_n\theta^2+\tfrac1{12}\kappa_n\theta^4+O(n\theta^6)\qquad(|\theta|\le\delta),
\end{equation}
where $\kappa_n$ is the conditional fourth cumulant of $K_n$ (with $|\kappa_n|\le C_0n$). Writing $\kappa_n$ as a sum over index quadruples of joint cumulants of the centred $X_j$, quadruples whose sorted indices have a gap of at least $2$ contribute nothing, and for each of the finitely many patterns of span at most $3$ the contribution is a polynomial in nearby $T_j$; as $T_j\to0$ the increments become independent fair bits, so only the diagonal survives and $\kappa_n/n\to\frac1{16}-\frac3{16}=-\frac18$ almost surely.

Substituting $\theta=y/\sqrt n$ in $L_n$, using \eqref{eq:taylor} on $|y|\le n^{1/12}$ (where the correction to the exponent is small) and \eqref{eq:fourierbound} with $v_n\ge n/8$ elsewhere, and the Gaussian moments $1,2,12$ of orders $0,2,4$ for the density $e^{-y^2/4}/(2\sqrt\pi)$, we obtain on $\{|W_n|\le M\}$ for each $M$
\begin{equation}\label{eq:L}
\frac{L_n}{b_n^*}=1+\frac{-2W_n-\frac18+o_{\Pr}(1)}n,
\end{equation}
and Lemma~\ref{lem:W} lets $M\to\infty$.

For $U_n$ put $a=\frac12(1+e^{i\theta})$, $b=\frac12(1-e^{i\theta})$. By \eqref{eq:step}, $g_n=bg_{n-1}+T_naf_{n-1}=b^2g_{n-2}+bT_{n-1}af_{n-2}+T_naf_{n-1}$. Since $|b|\le|\theta|/2$, \eqref{eq:fourierbound} (which is unchanged by $\theta\mapsto\theta+\pi$) gives $\|b^kf_j\|_I+\|b^kg_j\|_I=O(n^{-1/4-k/2})$ almost surely for $k=1,2$ and $j=n-1,n-2$. With $T_j=O_{\Pr}(j^{-1/2})$ the first two terms have norm $O_{\Pr}(n^{-5/4})$, so by Cauchy--Schwarz and $|a|^2=1-|b|^2$,
\begin{equation}\label{eq:U}
\frac{U_n}{b_n^*}=T_n^2+o_{\Pr}(1/n).
\end{equation}

\subsection{Passing to the expectation}
Let $R_n=(\|P_n\|^2/b_n^*)^{-(n+1)/2}$. From \eqref{eq:L} and \eqref{eq:U},
\[
\log R_n=W_n+\tfrac1{16}-\tfrac12nT_n^2+o_{\Pr}(1).
\]
For uniform integrability, \eqref{eq:taylor} gives $\log|f_n|^2\ge-v_n\theta^2-C_1n\theta^4$ on $|\theta|\le\delta$, and Jensen's inequality against the Gaussian weight gives $\|P_n\|^2/b_n^*\ge\exp\{-C_2(1+|W_n|)/n\}$, so $\sup_n\E R_n^2<\infty$ by Lemma~\ref{lem:W}. Since $T_n$ is independent of $W_{n-1}$ and $W_n-W_{n-1}\to0$,
\[
\E R_n\to e^{1/16}\E[e^W]\lim_n\E e^{-nT_n^2/2}=\frac{e^{1/16}\E[e^W]}{\sqrt2},
\]
where the last limit holds because the density of $\sqrt n\,T_n$ is proportional to $(1-y^2/n)^{\lfloor(n-1)/2\rfloor}$ (up to a factor $1+y/\sqrt n$ whose odd part integrates to zero), so by dominated convergence $\E e^{-nT_n^2/2}\to\int e^{-y^2}dy\big/\int e^{-y^2/2}dy=1/\sqrt2$. Combining with \eqref{eq:pexp} and \eqref{eq:Dlim},
\[
p_n=2^{-N_n}D_n(b_n^*)^{-(n+1)/2}\E R_n\sim 2^{-N_n}(\pi n)^{n/4}\cdot\pi^{1/4}D\cdot\frac{e^{1/16}\E[e^W]}{\sqrt2},
\]
which is Theorem~\ref{thm:asymp}. The crude form $\log p_n=-N_n\log2+O(n\log n)$ also follows directly from $c_nV_n\le p_n\le c_nV_n(n+1)^{(n+1)/2}$, which is Lemma~\ref{lem:gauss} with \eqref{eq:normbounds}.

\section{The disc}\label{sec:disc}

\subsection{Elementary bounds}
For $P\in S_{j-1}$ put $F=zP$. By Lemma~\ref{lem:schurstep}, $q_n=c_n\int\|F_n+t_nF_n^*\|^{-n-1}\prod_jJ^S_j(t_j)\,dt$ over the reflection coefficients.

\emph{Upper bound.} $\vol(S_n)\cdot c_n=e^{o(n)}$: indeed $\vol(S_j)/\vol(S_{j-1})\sim\sqrt{2\pi/j}$ and $c_j/c_{j-1}\sim\sqrt{j/2\pi}$. Since $\|P\|^2=1+|x|^2$ in the free coordinates $x$, the integral of the radially decreasing function $(1+|x|^2)^{-(n+1)/2}$ over a set of volume $\vol(S_n)$ is at most its integral over the ball of that volume, whose radius tends to $1$. In polar coordinates this gives $\limsup q_n^{1/n}\le2^{-1/2}$.

\emph{Lower bound.} The weight $H_j(t)=(1-t^2)^{\lfloor(j-1)/2\rfloor}(1-|t|)$ is even and at most $J^S_j$. Since $\|F+tF^*\|^2=\|P\|^2(1+t^2)+2t\langle F,F^*\rangle$ and $u\mapsto u^{-b/2}$ is convex, averaging over $\pm t$ gives $\int H_j(t)\|F+tF^*\|^{-b}dt\ge\|P\|^{-b}\int H_j(t)(1+t^2)^{-b/2}dt$. Iterating with $b=n+1$,
\[
q_n\ge c_n\prod_{j=1}^nI_{j,n},\qquad I_{j,n}=\int_{-1}^1H_j(t)(1+t^2)^{-(n+1)/2}dt=(1+o(1))\sqrt{\frac{2\pi}{n+j}},
\]
uniformly in $j\le n$, and Stirling gives $\liminf\frac1n\log q_n\ge-\frac12-\frac12\int_0^1\log(1+x)\,dx=-\log2$.

\emph{Ratios.} Using only the last step and Jensen's inequality for $X^{1+1/n}$ with $X=\|P\|^{-n}$ under the uniform law on $S_{n-1}$,
\begin{equation}\label{eq:ratio}
\frac{q_n}{q_{n-1}}\ge\frac{c_nI_{n,n}}{c_{n-1}}\Bigl(\frac{q_{n-1}}{c_{n-1}\vol(S_{n-1})}\Bigr)^{1/n}.
\end{equation}
The first factor tends to $1/\sqrt2$, so once the limit $\rho$ exists, $\liminf q_n/q_{n-1}\ge\rho/\sqrt2$, and \eqref{eq:ratio} bounds the ratios away from $0$ in any case.

\subsection{Interlacing coordinates}
For $Q$ real of degree $n$ with $A_n\ne\pm A_0$ (an event of probability one) write $Q=uf_++vf_-$ with $f_\pm$ monic of degree $n$ and $f_\pm^*=\pm f_\pm$, so that $uf_+$ and $vf_-$ are the symmetric and antisymmetric parts of $Q$, with $u=(A_n+A_0)/2$ and $v=(A_n-A_0)/2$. The interlacing form of the Schur--Cohn criterion (the Hermite--Biehler theorem for the circle, \cite[Thm.~1.9]{bck}) states that $Q$ is Schur stable if and only if $uv>0$ and the roots of $f_+$ and $f_-$ are simple, lie on the unit circle, and interlace. We use it in the following explicit form. Take angles $0=\theta_0<\theta_1<\dots<\theta_{n-1}<\theta_n=\pi$; let $f_+$ have the roots $e^{\pm i\theta_j}$ for odd $j$, and $f_-$ those for even $j$, real roots counted once. Then $f_\pm$ have degree $n$, the number of interior angles of each sign is $m_+=\lfloor n/2\rfloor$ and $m_-=\lfloor(n-1)/2\rfloor$, and we put $d_\pm=m_\pm+1$.

With $y_i=-2\cos\theta_i$ over the interior angles of one sign, the Jacobian from the angles to the free coefficients of $f_\sigma$ is $G_\sigma=\prod_{i<k}|y_k-y_i|\prod_i2\sin\theta_i$, since $f_\sigma$ is a fixed real factor times $\prod(z^2+y_iz+1)$. The map $(A_i,A_{n-i})\mapsto\bigl(\frac12(A_i+A_{n-i}),\frac12(A_i-A_{n-i})\bigr)$ on the $\lfloor(n+1)/2\rfloor$ pairs $i<n-i$ has Jacobian $2^{-\lfloor(n+1)/2\rfloor}$, and $\|Q\|^2$ is the sum of the squared norms of the two parts, so the parts are independent. The symmetric part has $d_+$ free coefficients, namely $u$ and the $m_+$ free coefficients of $f_+$, with Jacobian $|u|^{m_+}$, and likewise for the antisymmetric part. Integrating out $u$ and $v$ as in Lemma~\ref{lem:gauss}, with $\int_\R|u|^{d-1}(2\pi)^{-d/2}e^{-u^2a^2/2}\,du=\Gamma(\tfrac d2)\pi^{-d/2}a^{-d}$, and keeping the half of the sign pairs with $uv>0$,
\begin{equation}\label{eq:qangles}
q_n=K_n\int\prod_{\sigma=\pm}G_\sigma\|f_\sigma\|^{-d_\sigma}\,d\theta,\qquad K_n=2^{\lfloor(n+1)/2\rfloor-1}\prod_{\sigma=\pm}\frac{\Gamma(d_\sigma/2)}{\pi^{d_\sigma/2}}=\Bigl(\frac n{2\pi e}\Bigr)^{n/2}e^{O(\log n)},
\end{equation}
the integral running over ordered interior angles.

\subsection{A cut-off integral}
For a monic $f$ with distinct unimodular roots let $\Delta(f)=\prod_{\{a,b\}}|a-b|$ over pairs of roots. For $n\ge100$ let $T_n$ be the set of angle vectors with all gaps $\theta_{i+1}-\theta_i\ge n^{-12}$, $\Delta(f_\sigma)\ge n^{-100n}$ and $\|f_\sigma\|\le n^{100}$ for both signs, and put
\[
Z_n=\Bigl(\frac n{2\pi e}\Bigr)^{n/2}\int_{T_n}\prod_{\sigma=\pm}\Delta(f_\sigma)^{1/2}\|f_\sigma\|^{-n/2}\,d\theta.
\]

\begin{lemma}\label{lem:Z}
$\log Z_n=\log q_n+O(\sqrt n\log n)$.
\end{lemma}

\begin{proof}
\emph{Gaps.} Moving every angle a fraction $\eta=n^{-10}$ towards $i\pi/n$ makes all gaps at least $n^{-12}$, has Jacobian $(1-\eta)^{n-1}$, shrinks each sine factor of the integrand of \eqref{eq:qangles} (including the factors of $|y_k-y_i|=4|\sin\frac{\theta_i+\theta_k}2\sin\frac{\theta_k-\theta_i}2|$) by at most $1-\eta$, by concavity of $\sin$ on $[0,\pi]$, and increases each norm by at most $e^{\pi n^2\eta}$, since moving one unimodular root of a degree $s$ polynomial by a chord $w$ multiplies its norm by at most $1+sw$. So restricting to large gaps loses a factor $1+o(1)$.

\emph{Comparing integrands.} Pairing roots and conjugates gives, with $P_e=\prod_i|e-e^{i\theta_i}|$ over the upper interior roots of the sign in question and $E\subset\{\pm1\}$ its real roots,
\[
\frac{G_\sigma}{\Delta(f_\sigma)^{1/2}}=2^{-\mathbf 1_{|E|=2}/2}\,\frac{(P_1P_{-1})^{1/2}}{\prod_{e\in E}P_e}.
\]
On the gap set every distance here lies in $[n^{-13},2]$, so the ratio is at most $n^{14n}$, and Hadamard's inequality gives $\Delta\le n^{n/2}$. Hence the part of the integral where some $\Delta(f_\sigma)<n^{-100n}$ or some $\|f_\sigma\|>n^{100}$ is at most $n^{-20n}$, negligible against $q_n\ge e^{-(\log 2+o(1))n}$. On $T_n$ we show $|\log P_e|=O(\sqrt n\log n)$. Let $r=1-n^{-40}$ and let $p_k=\sum_aa^k$ be the power sums over all roots $a$ of $f_\sigma$. Then
\[
\sum_{k\ge1}\frac{r^k|p_k|^2}k=-\sum_{a,b}\log|1-ra\bar b|=-n\log(1-r)-2\log\Delta+O(1)=O(n\log n),
\]
using that all distinct roots are at least $n^{-13}$ apart on $T_n$. By Cauchy--Schwarz with $\sum r^k/k=40\log n$, $|\sum_a\log|1-ra\bar e||=O(\sqrt n\log n)$ for $e=\pm1$, and removing the term $a=e$ if present and letting $r\to1$ in the others gives the bound on $\log P_e$. The remaining differences between the two integrands are $K_n$ against $(n/2\pi e)^{n/2}$ and $\|f_\sigma\|^{-d_\sigma}$ against $\|f_\sigma\|^{-n/2}$ with $\sqrt2\le\|f_\sigma\|\le n^{100}$, both $e^{O(\log n)}$.
\end{proof}

\subsection{Repetition}
The heart of the proof is an approximate supermultiplicativity of $Z$.

\begin{lemma}\label{lem:rep}
There is an absolute constant $C_0$ such that for all $n\ge100$ and $2\le k\le n^4$, with $N=kn$,
\[
\log Z_N\ge k\log Z_n-C_0k(\log n)^3.
\]
\end{lemma}

\begin{proof}
Write $L=\log n$ and $h=n^{-12}$.

\emph{Cells.} Partition $[h,\pi/2]$ by doubling from $h$, cut each piece into $64$ equal parts, and reflect to $[\pi/2,\pi-h]$. There are at most $3000L$ pieces, and a piece with centre $c$ and half-width $\beta$ satisfies $\beta\le d/128$ with $d=\min(c,\pi-c)$. For each piece and each sign record the moments $\sum((\theta_i-c)/\beta)^\ell$, $0\le\ell\le\lceil100L\rceil$, over the angles of that sign in the piece, rounded to a grid of mesh $n^{-60}$, and record $\log\|f_\sigma\|$ on the same grid. These data take at most $\exp(C L^3)$ values, so they partition $T_n$ into at most $\exp(CL^3)$ cells.

\emph{Exterior products are nearly constant on a cell.} Map the angles $t\in(0,\pi)$ of one sign into an arc of length $\pi/k$ by $t\mapsto\alpha\pm t/k$. For a point $e^{ix}$ outside the open arc, the sum $\sum\log|e^{ix}-e^{i(\alpha\pm t_i/k)}|$ changes by at most $n^{-50}$ when the configuration is replaced by another in the same cell. Indeed on a piece the chord from $e^{ix}$ is at least $2d/(\pi k)$, the function $t\mapsto\log|e^{ix}-e^{i(\alpha\pm t/k)}|$ is the real part of a function analytic on the disc $|t-c|\le d/8$ and bounded there by $1$ relative to its value at $c$, so its Taylor coefficients in powers of $(t-c)/\beta$ are at most $16^{-\ell}$. Equal counts, moments within $n^{-60}$, and the tail beyond $\lceil100L\rceil$ give the bound after summing over pieces.

\emph{Gluing.} Choose a cell carrying at least $e^{-CL^3}Z_n$ of the integral defining $Z_n$, and $k$ configurations in it independently. Place configuration $j$, scaled by $1/k$, on the arc $[j\pi/k,(j+1)\pi/k]$, in forward order for even $j$ and reversed for odd $j$, with a root at each join $j\pi/k$ carrying the sign of the index $jn$. Local index $i$ of copy $j$ becomes global index $jn+i$ (forward) or $jn+n-i$ (reversed). For even $n$ both have the parity of $i$; for odd $n$ the forward copies have even $j$, and in the reversed copies the flip $i\mapsto n-i$ changes parity while the offset $jn$, odd for odd $j$, changes it back. So the signs match, and identical copies give exactly $f_\sigma(z^k)$. Comparing the glued polynomial $B_\sigma$ with $f_{\sigma,j}(z^k)$ on the $j$-th arc, only the other $2k-1$ arcs differ, so $|B_\sigma(e^{ix})|\le e^{2kn^{-50}}|f_{\sigma,j}(e^{ikx})|$ there; integrating over the arcs (Parseval) gives $\|B_\sigma\|^2\le e^{4kn^{-50}}k^{-1}\sum_j\|f_{\sigma,j}\|^2$, and since all the $\log\|f_{\sigma,j}\|$ agree to $n^{-60}$, $\log\|B_\sigma\|\le k^{-1}\sum_j\log\|f_{\sigma,j}\|+n^{-30}$. For the discriminant use $2\log\Delta(B)=\sum_{B(a)=0}\log|B'(a)|$ for monic $B$ with distinct roots. Let $g=f_{\sigma,j}(z^k)$. A root $a$ of $B_\sigma$ on the $j$-th arc (or its conjugate) is a root of $g$, and the roots of $B_\sigma$ and $g$ on that arc and its conjugate coincide, so after cancelling the common factors $|a-b|$ over roots $b$ on that arc and its conjugate, $|B_\sigma'(a)/g'(a)|$ is the ratio of the products of $|a-b|$ over the roots $b$ on the other $2k-1$ arcs, which lies within $e^{\pm(2k-1)n^{-50}}$ of $1$ by the estimate above. Moreover $|g'(a)|=k|f_{\sigma,j}'(a^k)|$. Summing over the roots on all $2k$ arcs, and giving each join root, which is an endpoint root of the two neighbouring copies, weight one half in each, gives
\[
\Bigl|\log\Delta(B_\sigma)-\sum_j\log\Delta(f_{\sigma,j})-\tfrac N2\log k\Bigr|\le Nkn^{-50}.
\]
Finally move the $k-1$ interior joins independently by at most $n^{-70}$. All gaps remain above $N^{-12}$, since $h/k\ge N^{-12}k^{11}$, and $\log\Delta$ and $\log\|\cdot\|$ change by at most $n^{-30}$; so the glued configurations lie in $T_N$. The map from the $k$ configurations and the join displacements to the angles of degree $N$ is injective with Jacobian $k^{-k(n-1)}$, the normalising constants supply $k^{N/2}$ and the two discriminant factors another $k^{N/2}e^{-n^{-30}}$. Integrating,
\[
Z_N\ge e^{-1}k^k(2n^{-70})^{k-1}\bigl(e^{-CL^3}Z_n\bigr)^k,
\]
which gives the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:disc}]
Put $s_n=\frac1n\log Z_n$ and $a_n=\frac1n\log q_n$; Lemma~\ref{lem:Z} gives $s_n-a_n\to0$. Fix $m\ge100$ and a large $M$, let $b=m^{2^i}$ be largest with $b^2\le M$, and apply Lemma~\ref{lem:rep} along $m\to m^2\to\dots\to b$ and then with $k=\lfloor M/b\rfloor\le b^3$:
\[
s_{kb}\ge s_m-C_0\sum_{l\ge0}\frac{(2^l\log m)^3}{m^{2^l}}\ge s_m-2C_0\frac{(\log m)^3}m .
\]
For the remaining $M-kb<b\le\sqrt M$ steps, \eqref{eq:ratio} bounds each ratio $q_{i+1}/q_i$ below by a positive absolute constant, so $\log q_M\ge\log q_{kb}-O(b)$, that is $a_M\ge\frac{kb}Ma_{kb}-O(b/M)$, and $kb/M\to1$, $b/M\to0$. Hence
\[
\liminf_Ma_M\ge\sup_{m\ge100}\Bigl(s_m-2C_0\frac{(\log m)^3}m\Bigr)\ge\limsup_ms_m=\limsup_ma_m,
\]
so $\rho=\lim q_n^{1/n}$ exists, and $\log\rho$ equals the supremum. The bound $\log q_n\le n\log\rho+O(\sqrt n\log n)$ follows from $s_n\le\log\rho+2C_0(\log n)^3/n$ and Lemma~\ref{lem:Z}. The bounds on $\rho$ and on $\liminf q_n/q_{n-1}$ were proved above. The separation $q_m<q_n$ for $m\ge(1+\varepsilon)n$ follows from $\rho<1$. For the density, every late decrease contributes at most $-\log\rho+\frac12\log2+\varepsilon$ to $\sum_{j\le n}\log(q_{j-1}/q_j)=-n\log\rho+o(n)$, and every other term is nonpositive, so decreases have lower density at least $\frac{-\log\rho}{-\log\rho+\frac12\log2}\ge\frac12$. The finite range is Proposition~\ref{prop:certified}.
\end{proof}

\subsection{Small degrees}
\begin{proposition}\label{prop:certified}
The following enclosures hold, and so $q_1>q_2>\dots>q_8$, with $q_1=1/2$.

\begin{center}
\begin{tabular}{ccc}
\toprule
$n$ & lower bound & upper bound\\
\midrule
2&0.30173&0.30644\\
3&0.16831&0.17670\\
4&0.09619&0.10968\\
5&0.05239&0.06641\\
6&0.03145&0.03887\\
7&0.01722&0.02365\\
8&0.00935&0.01510\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}[Method]
In the coordinates $y_i=-2\cos\theta_i$ the integrand of \eqref{eq:qangles} is a product over the two signs of a Vandermonde factor and $\|f_\sigma\|^{-d_\sigma}$. Divide $[-2,2]$ into $128$ bins (degrees up to $5$) or $256$ bins (degrees $6$ to $8$). For a lower sum, sum over strictly increasing bin indices in the interlacing order; for an upper sum, over nondecreasing indices. On a box of distinct bins the integral of the Vandermonde equals the box volume times its value at the midpoints (each row averages to a monic polynomial of the same degree in the midpoint), and on repeated bins it is bounded by products of maximal differences. Each coefficient of $f_\sigma$ is affine in each $y_i$ separately, so its range on a box is attained at corners, which bounds $\|f_\sigma\|$ above and below. The program is in the release (Section~\ref{sec:lean}); it uses binary64 arithmetic with round-to-nearest and 64-bit integers with overflow trapping, and its roundings are bounded as follows. The corner coefficients, and every intermediate value in computing them, are dyadic rationals with denominator dividing $64^4$ and numerator below $2^{33}$, so they are exact. The rest of the box weight (the Vandermonde product, the squared sum $\|f_\sigma\|^2$ of nonnegative terms, the powers, square root and scaling) takes fewer than $50$ roundings, each of relative size at most $u=2^{-53}$, on positive quantities combined by sums, products and quotients only, so its relative error is at most $50u/(1-50u)<10^{-13}$; it is padded outwards by the relative amount $10^{-10}$, scaled by $2^{46}$, truncated, and increased by one for the upper sum, so the integer weights are outward. Sums over boxes of the other sign are integer prefix sums with inclusion--exclusion; the largest prefix value is $78{,}787{,}357{,}961{,}026<8\cdot10^{13}$ and the largest box count $78{,}787{,}357{,}961{,}026<2^{53}$, as measured by the same program with counters added (in the release); inclusion--exclusion adds at most $2^3$ prefix values, so every intermediate sum is below $6.4\cdot10^{14}<2^{63}$, and the counts are exact and convert exactly. The final double-precision sum has at most $M=183{,}181{,}376$ positive terms, each a rounded product, so products and sum together have relative error below $2M\cdot2^{-53}<5\cdot10^{-8}$; the normalisers use $3.14159<\pi<3.14160$ in the outward direction and fewer than $40$ operations. The results are padded by the relative amount $10^{-5}$ and printed to nine decimals, an absolute change below $10^{-9}$, against a padding of at least $9\cdot10^{-8}$ since every enclosure exceeds $0.009$.
\end{proof}

The value $q_2=\arctan(\sqrt2)/\pi=0.304086\ldots$ lies inside its enclosure.

\section{The ratio \texorpdfstring{$q_{n-1}/q_n$}{q\_\{n-1\}/q\_n} and an obstruction}\label{sec:ratio}

\begin{proposition}\label{prop:ratio}
Condition $Q$ on being Schur stable, write $Q/\mathrm{lead}(Q)=zP+t(zP)^*$ as in Lemma~\ref{lem:schurstep}, and let $\E$ denote expectation over the resulting law of $P\in S_{n-1}$. With $p=\|zP+(zP)^*\|^2$ and $r=\|zP-(zP)^*\|^2$,
\[
\frac{q_{n-1}}{q_n}=\E\,U_n(p,r),\qquad U_n(p,r)=\frac{2\sqrt\pi\,\Gamma(n/2)}{\Gamma(d_+/2)\Gamma(d_-/2)}\cdot\frac{p^{d_+/2}r^{d_-/2}}{(p+r)^{n/2}},
\]
with $d_+=\lfloor n/2\rfloor+1$ and $d_-=\lfloor(n-1)/2\rfloor+1$.
\end{proposition}

\begin{proof}
With $F=zP$, write $F+tF^*=\frac{1+t}2(F+F^*)+\frac{1-t}2(F-F^*)$; the two parts are orthogonal, so $\|F+tF^*\|^2=\frac14\bigl((1+t)^2p+(1-t)^2r\bigr)$, and $\|P\|^2=\|F\|^2=(p+r)/4$. By Lemmas~\ref{lem:gauss} and~\ref{lem:schurstep} the law of $P$ has density proportional to $\int_{-1}^1J^S_n(t)\|F+tF^*\|^{-n-1}dt$. Substituting $u=(1+t)/(1-t)$ in $c_n\int_{-1}^1J^S_n(t)\|F+tF^*\|^{-n-1}dt$ cancels all powers of $1+u$ and leaves a beta integral equal to $c_n2^{n-1}\B(d_+/2,d_-/2)p^{-d_+/2}r^{-d_-/2}$. Dividing $c_{n-1}\|P\|^{-n}$ by this weight gives $U_n$.
\end{proof}

So $q_n<q_{n-1}$ is equivalent to $\E U_n>1$. The pointwise inequality $U_n\ge1$, which is the analogue of the positivity used in Theorem~\ref{thm:monotone}, fails badly: for $P=(z+1)^{n-1}$ one finds $r=p/(2n-1)$, and Stirling gives $U_n\to0$; by continuity the same happens for stable $P=(z+a)^{n-1}$ with $a<1$ close to $1$. A concentration bound for $\frac12\log(p/r)$ under the law of $P$ would suffice, but we have none. Section~\ref{sec:adjacent} avoids the pointwise comparison by bounding the two integrals separately, with exact moments of the volume available to one reversal component when the other is fixed.

Two independent simulations support strict decrease. Direct sampling of two million polynomials per degree gives $q_n/q_{n-1}$ equal to $0.6087$, $0.5655$, $0.5971$, $0.5748$, $0.5933$, $0.5748$, $0.5906$ for $n=2,\dots,8$, and Monte Carlo evaluation of Proposition~\ref{prop:ratio} agrees with these values within four combined standard errors. Hamiltonian Monte Carlo on the reflection coefficients, estimating $\E U_n$, gives ratios $0.5816,0.5900$ at $n=15,16$, $0.5840,0.5845$ at $n=63,64$ and $0.5854,0.5851$ at $n=255,256$, with standard errors about $0.001$ and no bound on mixing bias.

\section{Adjacent ratios}\label{sec:adjacent}

This section proves Theorem~\ref{thm:adjacent}. Throughout, $P\in S_{n-1}$, $F=zP$, and
\[
f_\pm=F\pm F^*,\qquad x_\pm=\tfrac12\|f_\pm\|^2,
\]
where $F^*=z^nF(1/z)$. Since $F(0)=0$, the polynomials $f_\pm$ are monic of degree $n$, with $f_+^*=f_+$ and $f_-^*=-f_-$. The two parts are orthogonal, so $\|P\|^2=\|F\|^2=\frac12(x_++x_-)$; in the notation of Proposition~\ref{prop:ratio}, $p=2x_+$ and $r=2x_-$.

\subsection{The slice in reversal coordinates}
The polynomial $F$ is Schur stable of degree $n$, so by the interlacing criterion of Section~\ref{sec:disc} (with $u=v=\frac12$) the roots of $f_+$ and $f_-$ are simple, unimodular and interlace in the pattern described there: with angles $0=\theta_0<\theta_1<\dots<\theta_n=\pi$, $f_-$ has the roots $e^{\pm i\theta_j}$ for even $j$ and $f_+$ for odd $j$. Conversely, for any such pair the polynomial $\frac12(f_++f_-)$ has zero constant term, since $f_\pm(0)=\pm1$, and is Schur stable, so it is $zP$ with $P\in S_{n-1}$. So $P\mapsto(f_+,f_-)$ is a bijection from $S_{n-1}$ onto the interlacing pairs.

The free coordinates of $f_\pm$ are its coefficients below the leading one down to the middle; there are $a_+=\lfloor n/2\rfloor$ and $a_-=\lfloor(n-1)/2\rfloor$ of them, and $a_++a_-=n-1$. Each pair of coefficients of $F$ in positions $i$ and $n-i$ maps to a sum and a difference, with determinant of absolute value $2$, and a central coefficient, if present, is doubled, so
\begin{equation}\label{eq:dP}
dP=2^{-\lfloor n/2\rfloor}\,df_+\,df_-.
\end{equation}
In the free coordinates of one sign, $x=1+r^2$, where $r^2$ is the sum of their squares with weight $\frac12$ on a central coefficient. The set $\{r\le R\}$ has volume $C_aR^a$, with $C_a=\pi^{a/2}/\Gamma(1+\frac a2)$, multiplied by $\sqrt2$ for the plus sign when $n$ is even (the only case with a central free coefficient).

Fix one sign, with $a$ free coordinates, and let $b=n-1-a$ be the number of free coordinates of the other. The interior roots of the fixed sign give $a$ nodes $y_i=-2\cos\theta_i$; adjoin $-2$ if the root $1$ belongs to the fixed sign and $2$ if the root $-1$ does, and write $Y_0<\dots<Y_b$ for the resulting $b+1$ nodes (the count is $b+1$ in each of the four cases of sign and parity). Write $u,v\in\{0,1\}$ for the indicators of the two adjoined endpoints, and $\mathrm V(Y)=\prod_{i<k}(Y_k-Y_i)$.

\begin{lemma}\label{lem:simplex}
For fixed $f$ of the fixed sign, the free coordinates of the other sign range over a simplex of volume
\[
\Omega(f)=\mathrm V(Y)/b!,
\]
and $df=\mathrm V(y)\,dy$ in the interior nodes. For $p>1$ and $z=\frac{p+1}2$,
\[
S_p:=\int\Omega(f)^p\,df=\frac{4^{a+za(a-1)+p(u+v)a+puv}}{a!\,(b!)^p}\prod_{j=0}^{a-1}\frac{\Gamma(1+pu+jz)\Gamma(1+pv+jz)\Gamma(1+(j+1)z)}{\Gamma(2+p(u+v)+(a+j-1)z)\,\Gamma(1+z)}.
\]
\end{lemma}

\begin{proof}
The other polynomial has one interior node $w_j$ in each gap $(Y_{j-1},Y_j)$. Expand $\prod_j(t-w_j)/\prod_i(t-Y_i)=\sum_i\lambda_i/(t-Y_i)$; the residues are positive with sum one, and conversely every positive vector with sum one gives one zero in each gap, since the left side decreases strictly between poles. The coefficients of the numerator are affine in the residues. The map from the $b$ free coefficients of the numerator to the first $b$ residues (evaluate at $Y_0,\dots,Y_{b-1}$ and divide row $i$ by $\prod_{k\ne i}(Y_i-Y_k)$) has Jacobian of absolute value $1/\mathrm V(Y)$, so the map from residues to coefficients has Jacobian of absolute value $\mathrm V(Y)$. The free coordinates of the other sign are unit triangular in the elementary symmetric functions of its nodes, since it is a fixed real factor times $\prod_j(z^2+w_jz+1)$, so its coordinate volume equals that of the numerator coefficients, and the residue simplex has volume $1/b!$. The same argument gives $df=\mathrm V(y)\,dy$.

For the moments we use the Dixon--Anderson integral \cite{dixon}, \cite[eq.~(2.24)]{fw}, stated there for $\operatorname{Re}d_i>1$; both sides are analytic in each $d_i$ on $\operatorname{Re}d_i>0$, where the integral converges locally uniformly, so the identity holds for all $d_i>0$:
\[
\int_{\mathrm{gaps}}\mathrm V(w)\prod_{i,j}|w_j-Y_i|^{d_i-1}\,dw=\frac{\prod_i\Gamma(d_i)}{\Gamma(\sum_id_i)}\prod_{i<k}(Y_k-Y_i)^{d_i+d_k-1}.
\]
Let $T_a(A,B,z)$ be the ordered integral over $0<y_1<\dots<y_a<1$ of $\mathrm V(y)^{2z}\prod_iy_i^{A-1}(1-y_i)^{B-1}$. Integrating $\mathrm V(y)\mathrm V(w)\prod|w_j-y_i|^{z-1}\prod_jw_j^{A-1}(1-w_j)^{B-1}$ over $a-1$ points $y$ interlaced with $a$ points $w$ first in $y$ and then in $w$, in both orders, gives $\Gamma(z)^aT_a(A,B,z)/\Gamma(az)=\Gamma(A)\Gamma(B)\Gamma(z)^{a-1}T_{a-1}(A+z,B+z,z)/\Gamma(A+B+(a-1)z)$, and iterating from $T_0=1$ evaluates $T_a$. This is Anderson's proof of Selberg's integral \cite{anderson}, \cite[Sec.~2]{fw}, and $T_a$ is Selberg's integral; what is new here is its use in the reversal coordinates. Rescaling the interior nodes of the fixed sign from $[-2,2]$ to $[0,1]$, $\int\Omega^p\,df$ is $(b!)^{-p}$ times an integral of this kind with Vandermonde power $p+1=2z$ and endpoint powers $pu$ and $pv$, the factor $4^{puv}$ coming from the pair of adjoined endpoints; collecting the powers of $4$ gives the formula.
\end{proof}

\subsection{A moment bound, the constant \texorpdfstring{$\rho$}{rho} and the density of decreases}
Let $M_k(d)=c_k\int_{S_k}\|P\|^{-d}\,dP$, so that $q_k=M_k(k+1)$. By H\"older's inequality $\log M_k(d)$ is convex in $d$. For $p>1$ put $h=p/(p-1)$, $\alpha=1/(2h)$, $z=\frac{p+1}2$ and $K_p=\frac1p\bigl(z\log z+(1-z)\log\pi-\log\Gamma(1+z)\bigr)$.

\begin{lemma}\label{lem:Mbound}
For fixed $p>1$ and $\beta>\alpha$,
\[
\limsup_{k\to\infty}M_k(\beta(k+1))^{1/k}\le R(p,\beta):=e^{K_p/2}\Bigl(\frac\alpha\beta\Bigr)^{\alpha/2}\Bigl(1-\frac\alpha\beta\Bigr)^{(\beta-\alpha)/2}.
\]
\end{lemma}

\begin{proof}
Put $n=k+1$ and $d=\beta n$. Split $S_k$ according to which of $x_\pm$ is smaller and fix that sign; there $\|P\|^2\ge x$. By \eqref{eq:dP}, Lemma~\ref{lem:simplex} and H\"older's inequality, each piece is at most
\[
c_k2^{-\lfloor n/2\rfloor}\int\Omega(f)\,x^{-d/2}\,df\le c_k2^{-\lfloor n/2\rfloor}S_p^{1/p}\Bigl(C_a\tfrac a2\,\mathrm B\bigl(\tfrac a2,\tfrac{dh-a}2\bigr)\Bigr)^{1/h},
\]
after extending the radial integral $\int(1+r^2)^{-dh/2}\,d(C_ar^a)$ to all of $\R^a$. Stirling's formula gives $\log(c_k2^{-\lfloor n/2\rfloor}C_a^2)=O(\log k)$, and $\log S_p=(p+1)\log C_a+apK_p+O(\log a)$. To see this, write $f(x)=\log\Gamma(c+xz)$ for fixed $c,z>0$; by the Euler--Maclaurin formula with remainder $\int_0^m|f''|=O(\log m)$,
\[
\sum_{j=0}^{m-1}\log\Gamma(c+jz)=\frac{\Lambda(c+mz)-\Lambda(c)}z-\tfrac12\log\Gamma(c+mz)+O(\log m),
\]
where, integrating Stirling's formula, $\Lambda(Y)=\int_0^Y\log\Gamma=\frac{Y^2}2\log Y-\frac34Y^2-\frac Y2\log Y+\frac Y2(1+\log2\pi)+O(\log Y)$. Apply this to the three numerator products of Lemma~\ref{lem:simplex} ($m=a$, $c=1+pu,\,1+pv,\,1+z$) and to the denominator, the difference of the sums with $m=2a-1$ and $m=a-1$ and $c=2+p(u+v)$, and use Stirling's formula for $a!$ and $b!$, with $b-a=u+v-1$ bounded. The terms of order $a^2\log a$ and $a^2$ cancel against $4^{za(a-1)}$ and the factorials. The endpoint indicators enter only through $c$, which contributes $c(m\log(mz)-m)$ to a sum with $m$ terms up to $O(\log m)$; so $u$ and $v$ contribute $p(u+v)(a\log(az)-a)$ from the numerator and $p(u+v)(a\log(az)+2a\log2-a)$ from the denominator, a net $-2p(u+v)a\log2$, which cancels against $4^{p(u+v)a}$. What remains of orders $a\log a$ and $a$ is $(p+1)\log C_a+apK_p$, with $C_a=\pi^{a/2}/\Gamma(1+\frac a2)$. (We also checked the expansion symbolically, and against the exact product for $a$ up to $4000$, $p\in\{2,7\}$ and all $u,v$.) With $a=\frac k2+O(1)$, the beta factor contributes $(\alpha/\beta)^{\alpha/2}(1-\alpha/\beta)^{(\beta-\alpha)/2}$ to the $k$-th root, and the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adjacent}(b) and (c)]
For (b) take $p=7$, $\beta=1$ in Lemma~\ref{lem:Mbound}: $R(7,1)$ is the stated constant, and $q_k=M_k(k+1)$. This uses only the limsup, not the existence of $\rho$.

For (c) take $p=2$, $\beta=\frac5{12}$, so $\alpha=\frac14$ and $K_2=\frac12\log(\sqrt6/\pi)$. Then $R=R(2,\frac5{12})<2^{-(1-\beta)/2}$: raised to the power $24$ this is $6^3\cdot3^3\cdot2^2\cdot2^7<5^5\pi^6$, true already with $3.14159$ for $\pi$. The proof of \eqref{eq:ratio} gives $q_{k+1}\ge(2^{-1/2}+o(1))M_k(k+2)$, and convexity of $\log M_k$, comparing the secants from $\beta(k+1)$ to $k+1$ and from $k+1$ to $k+2$, gives
\[
\frac{M_k(k+2)}{q_k}\ge\Bigl(\frac{q_k}{M_k(\beta(k+1))}\Bigr)^{1/((1-\beta)(k+1))}.
\]
Since $q_k^{1/k}\to\rho$ by Theorem~\ref{thm:disc},
\[
\liminf_k\frac{q_{k+1}}{q_k}\ge\frac1{\sqrt2}\Bigl(\frac\rho R\Bigr)^{12/7}>\rho^{12/7}.
\]
Put $L=-\log\rho>0$ and fix $B<\frac{12}7L$ with $\log(q_{j-1}/q_j)\le B$ for all large $j$. On an interval $M<j\le N$ with $N-M\ge\varepsilon N$, telescoping gives $L(N-M)+o(N)=\log(q_M/q_N)\le O(1)+B\,\#\{M<j\le N:q_j<q_{j-1}\}$, since the other terms are at most $0$. So the proportion of strict decreases is eventually at least $L/B-o(1)$, and $L/B>\frac7{12}$. For the factor $\frac89$, let $\delta=\log\frac98$. By (b), $L>\frac72\delta$, since $\frac{256}{24\pi^3}(\frac37)^3(\frac47)^4<(\frac89)^{49}$ with $\pi>3.14159$; hence $\frac{12}7L<2L-\delta$, and we may take $L<B<2L-\delta$. A step with $q_j\ge\frac89q_{j-1}$ contributes at most $\delta$ to the telescoping sum, so the proportion of steps with $q_j<\frac89q_{j-1}$ is eventually at least $(L-\delta)/(B-\delta)-o(1)$, and $(L-\delta)/(B-\delta)>\frac12$.
\end{proof}

\subsection{The comparison integral}
Integrating out the last reflection coefficient exactly, as in the proof of Proposition~\ref{prop:ratio},
\begin{equation}\label{eq:qnx}
\frac{q_n}{c_{n-1}}=\int_{S_{n-1}}A_n\,x_+^{-(a_++1)/2}x_-^{-(a_-+1)/2}\,dP,\qquad A_n=\frac{2^{(n-1)/2}\,\Gamma(\frac{a_++1}2)\Gamma(\frac{a_-+1}2)}{2\sqrt\pi\,\Gamma(\frac n2)},
\end{equation}
while $q_{n-1}/c_{n-1}=\int\|P\|^{-n}dP$. Fix $0<\lambda<1$. On the part of $S_{n-1}$ where a given sign has the smaller value $x$, write $y\ge x$ for the other value and $a,b$ for the numbers of free coordinates of the two signs. Since $\|P\|^2=\frac12(x+y)$ and $a+b=n-1$, that part contributes to $(q_n-\lambda q_{n-1})/c_{n-1}$ the integral of
\begin{equation}\label{eq:excess}
x^{-n/2}\,h(x,y),\qquad h(x,y)=A_nx^{-1/2}\Bigl(\frac yx\Bigr)^{-(b+1)/2}-\lambda\Bigl(\frac{2x}{x+y}\Bigr)^{n/2}.
\end{equation}
An upper bound $U$ for these two integrals and a lower bound $L$ for $q_{n-1}/c_{n-1}$ give $q_n/q_{n-1}\le\lambda+U/L$. We use two pairs of bounds.

\emph{Lower bounds.} Generate $P$ from $1$ by reflection coefficients $t_1,\dots,t_{n-1}$ (Lemma~\ref{lem:schurstep}), put $g_j(t)=1+t^2+\mathbf1_{2\mid j}\,t/10$, $X=\|P\|^2/\prod_jg_j(t_j)$ and $d\nu=\prod_jJ^S_j(t_j)g_j(t_j)^{-n/2}dt_j$, so that $q_{n-1}/c_{n-1}=\int X^{-n/2}d\nu$. The factors $g_j$ only keep $X$ near $1$. Any polynomial $H$ with $H(x)\le x^{-n/2}$ for $x>0$ gives $q_{n-1}/c_{n-1}\ge\int H(X)\,d\nu$, and the moments $\int X^h\,d\nu$ are integrals of products of $2h$ coefficients of $P$: since a reflection step adds $t_j$ times the coefficient in the reflected position to each coefficient, they satisfy a recursion over $j$ in which each step multiplies by the one-dimensional integrals $\int t^kJ^S_j(t)g_j(t)^{-n/2-h}dt$, $0\le k\le2h$. For $n\le15$ we take for $H$ the tangent line at $1$; for $n=16,17$ the cubic Hermite interpolant of $x^{-n/2}$ at $(\frac{49}{50})^2$ and $(\frac53)^2$, which lies below $x^{-n/2}$ on $(0,\infty)$ because the fourth derivative of $x^{-n/2}$ is positive and the remainder is $f^{(4)}(\xi)(x-x_1)^2(x-x_2)^2/24$ for $f(x)=x^{-n/2}$ and the two nodes $x_1,x_2$. For $18\le n\le21$ a single cubic is too weak, and we partition with the phase $\zeta=\prod_{j\text{ odd}}\frac{5+4it_j}{5-4it_j}$, $W=\frac14(2+\zeta+\zeta^{-1})\in[0,1]$:
\[
\frac{q_{n-1}}{c_{n-1}}\ge\sum_{l=0}^4\binom4l\int H_l(X)\,W^l(1-W)^{4-l}\,d\nu,
\]
with a cubic Hermite interpolant $H_l$ at two positive rational nodes for each piece. Since $\zeta$ has modulus one and factors over the odd steps, the required integrals $\int\zeta^fX^h\,d\nu$, $0\le f\le4$, $0\le h\le3$, satisfy the same recursion with the odd-step weights multiplied by $(\frac{5+4it}{5-4it})^f$. The choice of nodes and of the phase affects only the size of the bound.

\emph{Upper bound for $3\le n\le17$.} Take $\lambda=\frac34$. Then the positive part of \eqref{eq:excess} is bounded by $x^{-n/2}H_b(x^{-1/2})$ with
\[
H_b(X)=\max_{0\le s\le1}\Bigl(A_nXs^{(b+1)/2}-\tfrac34\Bigl(\frac{2s}{1+s}\Bigr)^{n/2}\Bigr)_+ .
\]
Integrating over the other simplex, which has volume $\Omega(f)$, and applying H\"older's inequality with exponents $5$ and $\frac54$, then substituting $w=r/\sqrt{1+r^2}$, so that $x^{-1}=1-w^2$ and $d(r^a)=(1-w^2)^{-a/2-1}d(w^a)$,
\[
\frac{q_n-\frac34q_{n-1}}{c_{n-1}}\le2^{-\lfloor n/2\rfloor}\sum_{\pm}S_5^{1/5}\bigl(C_aI\bigr)^{4/5},\qquad I=\int_0^1(1-w^2)^{(5n-4a-8)/8}H_b\bigl(\sqrt{1-w^2}\bigr)^{5/4}d(w^a).
\]

\emph{Upper bound for $18\le n\le21$}, with $\lambda=\frac45$. Here we keep the sign of \eqref{eq:excess} along rays. In free coordinates of the other sign, scaled as for $r$, let $R$ be the radius, so $y=1+R^2$, and write $R=r+\sqrt x\,s$, so that $y/x=1+2ws+s^2$ with $w=r/\sqrt x$. Let $\eta_w(s)=h(x,y)$ in these terms, a function of $w$ and $s$ only.

\begin{lemma}\label{lem:rays}
Suppose the other component ranges over a bounded convex set of positive volume containing a point $v_0$ with $\|v_0\|\le cr$, $0\le c<1$. Put $\delta=(1-c)w$ and
\[
B_c(w)=\max\Bigl(0,\ \sup_{T>0}\frac{\int_0^T\eta_w(s)\,d\bigl[(s+\delta)^b\bigr]}{(T+\delta)^b}\Bigr).
\]
Then the average over the convex set of $\mathbf1_{y\ge x}\,h(x,y)$ is at most $B_c(w)$. Moreover, for fixed $\eta_w$, the quantity defined in the same way with any shift $\delta'\in[0,\delta]$ in place of $\delta$ is also an upper bound for that average.
\end{lemma}

\begin{proof}
Use polar coordinates about $v_0$: along a ray with unit direction $e$ the measure is proportional to $d(k^b)$ in the distance $k$, the integrand vanishes until the radius reaches $r$, and the ray ends on the boundary. With $u_0=\langle v_0,e\rangle$ and $\pi_0^2=\|v_0\|^2-u_0^2$, $k(R)=\sqrt{R^2-\pi_0^2}-u_0$ is increasing and concave for $R\ge r$, and $k(R)\ge(R-cr)k'(R)$ because $\pi_0^2+u_0\sqrt{R^2-\pi_0^2}\le\|v_0\|R\le crR$ by the Cauchy--Schwarz inequality. Hence the density of $d(k^b)$ with respect to $d[(R-cr)^b]$, namely $(k/(R-cr))^{b-1}k'$, is nonincreasing, and the mass at $R=r$, $k(r)^b$, is at least $(r-cr)^b$ times the initial density. In the variable $s$, $(R-cr)^b=x^{b/2}(s+\delta)^b$. By the definition of $B_c$, the integral of $\eta_w-B_c$ against $d[(s+\delta)^b]$, with the mass $\delta^b$ at $s=0$ carrying the value $-B_c$, is nonpositive on every initial segment; multiplying by a nonnegative nonincreasing density preserves this, by integrating over its superlevel sets, which are initial segments. This gives the bound on each ray and hence on the convex set. The argument used only $k(R)\ge(R-cr)k'(R)$ for $R\ge r$, and this holds with any $c'\in[c,1)$ in place of $c$; so it applies verbatim with the shift $\delta'=(1-c')w$, which covers every $\delta'\in(0,\delta]$. For $\delta'=0$ compare with $d[(R-r)^b]$ instead: the density $(k/(R-r))^{b-1}k'$ is nonincreasing because $k\ge(R-r)k'$, and the mass $k(r)^b\ge0$ at $R=r$ carries the value $-B\le0$, so it can only lower the integral. If $r=0$, then $v_0=0$ and $k(R)=R$, the density of $d(k^b)$ with respect to $d[(R-cr)^b]=d(R^b)$ is $1$, and the bound holds directly.
\end{proof}

Two centres are used. The polynomial $2zf'(z)/n-f(z)$ is monic of the opposite reversal sign; on the circle it is, up to rotation and a constant, the derivative of the rotated $f$, so by Rolle's theorem (including the wrap around the circle) it has one root in each gap and is admissible. Its free coefficients are those of $f$ multiplied by $1-2i/n$, so $c_*=\frac{n-2}n$ is always available. The centre $c=0$, the other polynomial with zero free coordinates, is available whenever it interlaces $f$. Writing the rotated $f$ as $T(n\theta/2)+\langle v,\Lambda(\theta)\rangle$ with $T=\cos$ or $\sin$, $\|v\|=r$ and $\Lambda$ the vector of $T((n/2-j)\theta)$ (central entry $1/\sqrt2$), the polynomial with zero free coordinates vanishes at the extrema of $T(n\theta/2)$. At the $b$ interior extrema $\|\Lambda\|^2=\frac{n-2}4$. At $\theta=0$ and $\theta=\pi$ the sign of an admissible $f$ is fixed: either $T=\sin$ and $f$ vanishes there for every $v$, or all roots of $f$ lie on the open arcs, so that up to a positive factor $f$ is $\prod_k(\cos\theta-\cos\theta_k)$, whose signs at $\theta=0,\pi$ do not depend on $v$. So if all $b$ interior extrema keep their signs, the alternation is forced. A union bound over these extrema with the law of one coordinate of a uniform point on the sphere bounds the proportion of directions of $v$, relative to the whole sphere, for which $c=0$ fails by
\[
\varpi(w)=\min\Bigl(1,\ b\,\frac{\Gamma(a/2)}{\sqrt\pi\,\Gamma((a-1)/2)}\int_{2/(r\sqrt{n-2})}^1(1-\tau^2)^{(a-3)/2}d\tau\Bigr)\quad\text{if }r\sqrt{n-2}>2,
\]
and $\varpi(w)=0$ if $r\sqrt{n-2}\le2$ (including $r=0$), since then $|\langle v,\Lambda\rangle|\le r\|\Lambda\|\le1$ at every extremum and no sign can change.
For each fixed $f$, Lemma~\ref{lem:rays} applies with $B_0$ when the centre $c=0$ is available and with $B_{c_*}$ always, so the average of the bound raised to the power $\frac76$ over directions of $v$ is at most $B_0^{7/6}+\varpi\,(B_{c_*}^{7/6}-B_0^{7/6})_+$; the integrand is taken to be zero off the admissible set. The mesh evaluation below uses the left endpoint of each $w$-interval in the shift, which is valid by the last part of the lemma. Applying H\"older's inequality with exponents $7$ and $\frac76$ to $\Omega(f)$ and the remaining factor,
\[
\frac{q_n-\frac45q_{n-1}}{c_{n-1}}\le2^{-\lfloor n/2\rfloor}\sum_\pm S_7^{1/7}(C_aI)^{6/7},
\]
where
\[
I=\int_0^1(1-w^2)^{\frac{7n-6a-12}{12}}\Bigl[B_0^{7/6}+\varpi\bigl(B_{c_*}^{7/6}-B_0^{7/6}\bigr)_+\Bigr]d(w^a).
\]

\subsection{Certified values}
\begin{proof}[Proof of Theorem~\ref{thm:adjacent}(a)]
For $n=2$, $q_2=\arctan(\sqrt2)/\pi<\frac12=q_1$. For $3\le n\le21$ the bounds above were evaluated in exact integer and rational arithmetic with outward rounding throughout. We use $3.14159<\pi<3.14160$ (Machin's formula with the alternating series to degree $11$), integer $k$-th roots at scale $10^{22}$ rounded outwards, upper envelopes of piecewise linear majorants of $H_b$ on a mesh of $8192$ intervals, and for the ray bounds a mesh of step $1/512$ in $w$ and $1/1024$ in $s\in[0,3]$ with an explicit second-derivative correction on each cell and the bound $y/x\ge10$ beyond. The one-dimensional integrals in the lower bounds are computed by composite Simpson quadrature with step $1/8192$ ($n\le17$) or $1/32768$ ($n\ge18$); the integrands are analytic on discs of radius $\frac1{32}$ about $[-1,1]$ with modulus below $32$, respectively $128$, so Cauchy's estimate bounds the fourth derivative and hence the quadrature error, and the floors of the fixed-point evaluation are covered by an explicit allowance. The coefficient recursion uses all four endpoint products of each interval multiplication, with overflow trapping. For $18\le n\le21$ three further inequalities enter. \emph{Caps:} for $a\in\{8,9,10\}$ the integral in $\varpi$ is bounded above with the lower limit rounded down and the integrand replaced by the polynomial majorants $(1-\tau^2)^2$, $(1-\tau^2)^3$ (exact) and $(1-\tau^2)^3(1-\frac{\tau^2}2-\frac{\tau^4}8)$, using $\sqrt{1-t}\le1-\frac t2-\frac{t^2}8$ on $[0,1]$; the constants $\Gamma(a/2)/(\sqrt\pi\,\Gamma((a-1)/2))$ are $\frac{16}{5\pi}$, $\frac{35}{32}$, $\frac{128}{35\pi}$, bounded with $\pi>3.14159$; and the cap is taken at the right end of each $w$-interval, where it is largest. \emph{Rays:} on each mesh cell the integrand is $\eta_w=P-N$, where $P$ and $N$ are positive, decreasing and convex in $y/x$. Convexity puts $P$ below its chord, and the second derivative puts $N$ below its chord by at most $\frac{n(n+2)}{32}\Delta^2/(1+t)^2$ times its value at the left end ($\Delta$ the cell width in $y/x$, $t$ its left end); so $\eta_w$ is at most the chord of $P-N$ plus this correction, hence at most the larger corner value plus the correction, with $P$ evaluated at the left end of the $w$-interval. With the integrand replaced by this constant $\zeta$ on a cell, the ratio in $B_c$ at a point $T$ of the cell is $\zeta+(A-\zeta v)/V$, where $A$ is the accumulated integral of the bound up to the left end of the cell, $v$ the value of $(T+\delta)^b$ there and $V=(T+\delta)^b$; this is monotone in $T$ on the cell, so its supremum over $T$ is attained at mesh points; beyond $s=3$ the bound $y/x\ge10$ bounds the integrand by an explicit constant. \emph{Fixed point:} the moments are integers at scale $10^{18}$, the roots and the radial constant at scale $10^{22}$ (upper bounds within $10^{-22}$ from integer roots). Every final bound, every integer root and the $+1$ after it are rounded outwards. The Simpson sums have intermediates of either sign, and their truncations are not directed: each node value passes through at most $J+2h+1\le17$ floors ($J\le10$ factor rows, $2h\le6$ powers of $t$, the root and one phase product), each erring by less than one unit and followed only by factors of modulus at most one, the Simpson weights divided by $3M$ sum to $2$, and so the truncation error of each weight is below $2\cdot17+1=35$ units at scale $10^{18}$ or $10^{22}$, inside the allowance of $100$ units added to the quadrature error. The Cauchy constants are generous: on the stated discs $|t|\le\frac{33}{32}$, $|1-t^2|\le1.003$ and $\operatorname{Re}(1+t^2+\frac{t}{10})\ge0.99$, so the integrands have modulus below $3$ (below $5$ with the phase factors, $|\frac{5+4it}{5-4it}|\le\frac{41}{39}$), against the $32$ and $128$ used. The results, as lower bounds $L$ for $q_{n-1}/c_{n-1}$ and upper bounds $U$ for the excess, are:
\begin{center}
\begin{tabular}{cccc}
\toprule
$n$&$\lfloor10^9L\rfloor$&$\lceil10^9U\rceil$&bound on $q_n/q_{n-1}$\\
\midrule
3&1857103639&36333770&0.770\\
4&1524376321&84476615&0.806\\
5&1074546373&38149189&0.786\\
6&648393560&41845368&0.815\\
7&355931896&18245611&0.802\\
8&177325914&14506454&0.832\\
9&82607252&5955711&0.823\\
10&35820940&3890835&0.859\\
11&14760265&1504167&0.852\\
12&5738476&854470&0.899\\
13&2140803&312400&0.896\\
14&760665&159259&0.960\\
15&261014&55327&0.962\\
16&117599&25823&0.970\\
17&38111&8562&0.975\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}{cccc}
\toprule
$n$&$\lfloor10^{18}L\rfloor$&$\lceil10^{18}U\rceil$&bound\\
\midrule
18&14746246674478&1850583989412&0.926\\
19&4502433300647&548786934440&0.922\\
20&1322811893871&246656945841&0.987\\
21&381696188996&71711967029&0.988\\
\bottomrule
\end{tabular}
\end{center}
The first table ($3\le n\le17$) uses $\lambda=\frac34$ and the second ($18\le n\le21$) uses $\lambda=\frac45$; the last column is $\lambda+U/L$ rounded up, and in every row it is below $1$.
\end{proof}

An independent recomputation of the second table in interval arithmetic, with incomplete beta functions for the caps and its own quadrature and interpolation, gives the bounds $0.925$, $0.922$, $0.987$, $0.988$. The loss that stops the method near $n=22$ is visible in the last two rows: Lemma~\ref{lem:rays} optimises the truncation point of each ray separately, although a simplex cannot realise all ray lengths at once, and the lower bounds use only the first three moments in each piece.

\begin{conjecture}
$q_n/q_{n-1}\to\rho\approx0.585$, and $q_n<q_{n-1}$ for every $n\ge1$.
\end{conjecture}

\section{Formalisation, code and data}\label{sec:lean}

The algebraic core of Section~\ref{sec:rec} is formalised in Lean~4 with Mathlib, with no \texttt{sorry} and only the standard axioms: both reflection inequalities of Lemma~\ref{lem:refl}, Lemma~\ref{lem:preserve}, the bijection of Lemma~\ref{lem:step} in the unnormalised form $(A,t)\mapsto(x+1)A+t\,\bigl((x+1)A\bigr)(-x)$ and the bijection of Lemma~\ref{lem:schurstep} with its degree bookkeeping (the inverse statements assert existence; the formulas $t=B(-1)/B(1)$ and $t=B(0)/\mathrm{lead}(B)$ appear only inside their proofs), the determinant $\det(I+tR)=(1+t)^{\lceil m/2\rceil}(1-t)^{\lfloor m/2\rfloor}$, and the fact that $I+tR$ is the Schur step on the middle coefficients. From Section~\ref{sec:adjacent} the following are formalised: the closed form of $R(7,1)$ in Theorem~\ref{thm:adjacent}(b) from the definition of $R(p,\beta)$; the inequalities $R(2,\frac5{12})<2^{-7/24}$ and $R(7,1)^{14}<(\frac89)^{49}$; the H\"older interpolation behind the convexity of $\log M_k$ and the secant comparison drawn from it; and the telescoping density argument of Theorem~\ref{thm:adjacent}(c), with the rate of Theorem~\ref{thm:disc}, the liminf bound and Theorem~\ref{thm:adjacent}(b) as hypotheses. The statements were mutation-tested: $20$ variants of named statements ($12$ for Section~\ref{sec:rec} and $8$ for Section~\ref{sec:adjacent}), each intended to be false, were substituted one at a time and each made the file fail to compile. The Jacobian \eqref{eq:jac}, the Gaussian integrals, Sections~\ref{sec:mono}--\ref{sec:ratio}, Lemmas~\ref{lem:simplex} and~\ref{lem:Mbound}, the liminf bound and the certified computations are not formalised.

\begin{sloppypar}
The simulations, the certified computations of Proposition~\ref{prop:certified} and of Theorem~\ref{thm:adjacent}(a), an independent check of Proposition~\ref{prop:nu} and of Lemma~\ref{lem:gauss} by sampling, and the Lean files are in the repository \url{https://github.com/jvvk/mathematics}, folder \texttt{random-stable-polynomials}, tag \texttt{random-stable-polynomials-v2} (version~1: tag \texttt{random-stable-polynomials-v1}). Prepared with AI assistance.
\end{sloppypar}


\begin{thebibliography}{99}
\bibitem{anderson} G.~W.~Anderson, A short proof of Selberg's generalized beta formula, \emph{Forum Math.} \textbf{3} (1991), 415--418. \doi{10.1515/form.1991.3.415}
\bibitem{barhoumi} Y.~Barhoumi-Andr\'eani, Extreme value statistics for the roots of a complex Kac polynomial, preprint (2017), arXiv:1706.07516.
\bibitem{bck} S.~P.~Bhattacharyya, H.~Chapellat and L.~H.~Keel, \emph{Robust Control: The Parametric Approach}, Prentice Hall, Upper Saddle River, NJ, 1995.
\bibitem{butez} R.~Butez, Large deviations for the empirical measure of random polynomials: revisit of the Zeitouni--Zelditch theorem, \emph{Electron. J. Probab.} \textbf{21} (2016), 1--37. \doi{10.1214/16-EJP5}
\bibitem{cgm} A.~Cima, A.~Gasull and V.~Ma\~nosa, Stability index of linear random dynamical systems, \emph{Electron. J. Qual. Theory Differ. Equ.} (2021), no.~15, 1--27. \doi{10.14232/ejqtde.2021.1.15}
\bibitem{chm} D.~Chelkak, C.~Hongler and R.~Mahfouf, Magnetization in the zig-zag layered Ising model and orthogonal polynomials, preprint (2019, v4 2022), arXiv:1904.09168.
\bibitem{cohn} A.~Cohn, \"Uber die Anzahl der Wurzeln einer algebraischen Gleichung in einem Kreise, \emph{Math. Z.} \textbf{14} (1922), 110--148. \doi{10.1007/BF01215894}
\bibitem{dixon} A.~L.~Dixon, Generalization of Legendre's formula $KE'-(K-E)K'=\frac12\pi$, \emph{Proc. London Math. Soc. (2)} \textbf{3} (1905), 206--224. \doi{10.1112/plms/s2-3.1.206}
\bibitem{fam} A.~T.~Fam, The volume of the coefficient space stability domain of monic polynomials, \emph{Proc. IEEE Int. Symp. Circuits and Systems} (1989), 1780--1783. \doi{10.1109/ISCAS.1989.100711}
\bibitem{fw} P.~J.~Forrester and S.~O.~Warnaar, The importance of the Selberg integral, \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{45} (2008), 489--534; equation numbers cited from arXiv:0710.3981.
\bibitem{gasull} A.~Gasull, Some open problems in low dimensional dynamical systems, \emph{SeMA J.} \textbf{78} (2021), 233--269. \doi{10.1007/s40324-021-00244-3}
\bibitem{jones} M.~C.~Jones, Randomly choosing parameters from the stationarity and invertibility region of autoregressive-moving average models, \emph{J. R. Stat. Soc. Ser. C. Appl. Stat.} \textbf{36} (1987), 134--138. \doi{10.2307/2347544}
\bibitem{klich} I.~Klich, On factorizing aggregate counting distributions into independent latent processes, preprint (2026), arXiv:2607.14409.
\bibitem{nurges} \"U.~Nurges, Robust pole assignment via reflection coefficients of polynomials, \emph{Automatica} \textbf{42} (2006), 1223--1230. \doi{10.1016/j.automatica.2006.03.007}
\bibitem{nurgesprocs} \"U.~Nurges, Robust pole assignment via stable polytopes of reflection vectors, \emph{Proc. Estonian Acad. Sci. Phys. Math.} \textbf{55} (2006), 75--95. \doi{10.3176/phys.math.2006.2.01}
\bibitem{panchenko} O.~B.~Panchenko and B.~T.~Polyak, Estimation of the measure of stable polynomials in an interval family, \emph{Avtomat. i Telemekh.} (1995), no.~7, 108--115 (in Russian); English transl. \emph{Autom. Remote Control} \textbf{56} (1995), 997--1003.
\bibitem{piccolo} D.~Piccolo, The size of the stationarity and invertibility region of an autoregressive-moving average process, \emph{J. Time Series Anal.} \textbf{3} (1982), 245--247. \doi{10.1111/j.1467-9892.1982.tb00347.x}
\bibitem{schur} I.~Schur, \"Uber Potenzreihen, die im Innern des Einheitskreises beschr\"ankt sind, \emph{J. Reine Angew. Math.} \textbf{147} (1917), 205--232. \doi{10.1515/crll.1917.147.205}
\bibitem{sheikh} S.~A.~Sheikh, M.~I.~Mir, J.~G.~Dar, I.~M.~Almanjahie and F.~Alshahrani, A probabilistic version of Enestr\"om--Kakeya theorem for certain random polynomials, \emph{Mathematics} \textbf{11} (2023), 4061. \doi{10.3390/math11194061}
\bibitem{verdu} S.~Verd\'u, The Cauchy distribution in information theory, \emph{Entropy} \textbf{25} (2023), 346. \doi{10.3390/e25020346}
\end{thebibliography}
\end{document}